\documentclass[11pt,a4paper]{article}
\usepackage[hmargin=27mm,vmargin=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,graphicx,xcolor,placeins}
\definecolor{ink}{HTML}{194C80}
\usepackage[colorlinks,allcolors=ink,pdfauthor={Hou-Man Chin and Tobias Gehring},pdftitle={Practical heterodyne detection and direct privacy amplification for discrete-modulation CV-QKD}]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathcal F_A}
\newcommand{\eps}{\varepsilon}
\newcommand{\pa}{\varepsilon_{\rm PA}}
\newcommand{\etad}{\eta_{\rm d}}
\newcommand{\nuel}{\nu_{\rm el}}
\newcommand{\vdet}{v_{\rm det}}
\newcommand{\tdet}{t_{\rm det}}
\newcommand{\bits}{\log_2}
\newcommand{\fig}[3]{\begin{figure}[htbp]\centering\includegraphics[width=\linewidth]{figures/#1.pdf}\caption{#2}\label{#3}\end{figure}}
\title{\bfseries Practical heterodyne detection and\\direct privacy amplification for\\discrete-modulation CV-QKD\\[5pt]
\large Composable finite-key security against coherent attacks}
\author{Hou-Man Chin and Tobias Gehring\\[2pt]
\small\itshape Celare Quantum Communications ApS, Copenhagen, Denmark}
\date{\small 2 January 2027}
\begin{document}
\maketitle
\begin{abstract}
We consider discrete-modulation continuous-variable quantum key
distribution with a trusted heterodyne receiver of finite efficiency,
nonzero electronic noise and finite measurement resolution. We extend
the Gaussian de Finetti reduction to this setting by relating tests
on the measured record to a photon-number cutoff on the incident field
and retaining the private detector output in the calculation of Eve's
conditional state. We derive a deterministic acceptance rule for bounded
quantization cells. For a uniform grid, independent Gaussian receiver
noise yields a second rule with a block-dependent rounding margin
and an explicit failure probability. We also prove a direct privacy
amplification bound. For squared amplitude error $\Delta$ and hash
parameter $\pa$, the secrecy contribution is at most
$\Delta+\pa(1+\sqrt{\Delta})/2$. Under explicit source, reconstruction
and disclosure hypotheses, we obtain a composable finite-key bound
against coherent attacks for a fixed length or a length selected from
a finite set of score thresholds. Numerical estimates for shaped
256-ary quadrature amplitude modulation compare trace-distance replacement
with direct hashing under the same three optical tests. At $40\,\mathrm{km}$ and
$10^8$ symbols with a trusted receiver of efficiency $0.72$ and
electronic noise $0.04$ shot-noise units, the estimated signed key
budgets are $-5{,}451$ and $571{,}093$ bits per accepted block,
respectively for replacement and direct hashing. The latter gives
$0.00571$ bits per symbol. These illustrative estimates use continuous
thresholds, $90\%$ retention of the reference information and a local
leakage search.
\end{abstract}

\section{Introduction and main results}
Discrete-modulation continuous-variable quantum key distribution
(CV-QKD) replaces continuous Gaussian modulation with a finite
constellation of coherent states, simplifying state preparation and
error-correction decoding while aiming for high secret key rates over
metropolitan and long-haul fibre links. In a reverse-reconciliation
protocol, Alice sends coherent states drawn from a finite
constellation, Bob performs heterodyne detection on every pulse,
public parameter-estimation tests bound Eve's potential information,
reverse reconciliation allows Alice to infer Bob's raw bit string,
and privacy amplification compresses the reconciled string into a
composable secret key.

\paragraph{Prior security analyses.}
For a finite constellation, the security analysis must account for
the departure of the source distribution from Gaussian modulation~\cite{ghorai,lin2019}. Earlier
analyses incorporate trusted detector noise in the asymptotic
limit~\cite{lin} and in the finite-size regime under independent and
identically distributed (i.i.d.) collective
attacks~\cite{kanitschar}. To handle general coherent attacks
on finite blocks, Ref.~\cite{lev} extends the Gaussian de Finetti
reduction of Ref.~\cite{lev2017} from Gaussian modulation to
arbitrary discrete modulations, assuming ideal continuous-output
heterodyne detection and identifying trusted detector noise and
finite measurement precision as key open
extensions~\cite[Sec.~5]{lev}. In parallel, entropy-accumulation
frameworks establish finite-key security against coherent attacks for
discrete modulation~\cite{bauml,pascual}, with recent extensions
combining infinite-dimensional marginal-constrained entropy
accumulation (iMEAT)~\cite{kamin} or dimension
reduction~\cite{navarro} with trusted nonideal detectors for
quadrature phase-shift keying (QPSK).

\paragraph{Structure of the Gaussian de Finetti reduction.}
The proof in Ref.~\cite{lev} proceeds in five stages.
First, a \emph{source comparison} relates Alice's discrete coherent-state
constellation to an entanglement-based continuous Gaussian reference
at a logarithmic cost per mode. Second, a \emph{photon-number cutoff}
projects the incoming optical block onto a bounded total-photon-number
subspace with controlled error. Third, on that truncated subspace,
a purification of the virtually symmetrized state is expanded in a continuous family of
virtual i.i.d.\ two-mode Gaussian states---the \emph{Gaussian
frame}---indexed by their covariance matrices. Fourth, measured
\emph{optical acceptance tests} exponentially suppress every virtual
Gaussian component incompatible with the observed statistics, leaving
a surviving \emph{compatible region} $\mathcal G$ of candidate
Gaussian states. Fifth, a \emph{smoothing} step plays the role of
bounding the smooth min-entropy $H_{\min}^\eps$. It approximates each
surviving component by a nearby operator dominated by a single
reference state, after which \emph{privacy amplification} extracts a
uniform secret key. The worst-case finite-size R\'enyi leakage over
$\mathcal G$ (the finite-size analogue of Eve's Holevo information
$\chi(E:Y)$) is referred to below as the \emph{compatible leakage}.

\paragraph{Contributions.}
The receiver enters the reduction at three distinct stages. The
source comparison uses Bob's noisy outcome, the energy test bounds
the photon number incident on his detector, and the conditional
R\'enyi moment depends on which outputs remain private. We derive
these three quantities from a common measurement model in
Sections~\ref{sec:protocol}--\ref{sec:optical}. We also give two
sufficient criteria for accepting a block from its digitized record.
The statistical criterion uses a single exceptional event for all
thresholds of a fixed score. This permits the same error allowance
when the protocol selects a key length after measurement.

Section~\ref{sec:direct} proves an extraction theorem for an arbitrary
classical--quantum ensemble admitting a dominated amplitude
approximation. Hashing the mixed products of the approximation and
its residual reduces the standalone reconstruction penalty from order
$\sqrt{\Delta}$ to order $\Delta$. The hashing term retains a contribution
$\pa\sqrt{\Delta}/2$.
Section~\ref{sec:ledger} applies the theorem to the Gaussian frame.
We distinguish the initial public observation, for which a common
operator bound must be established, from subsequent messages, whose
disclosure is bounded by counting transcripts. Section~\ref{sec:numerics}
isolates the effect of the extraction rule for ideal and trusted
nonideal receivers. The rates refer to accepted blocks at a single
length with continuous test thresholds.

\section{Protocol and trusted receiver model}\label{sec:protocol}
Earlier CV-QKD analyses established the trusted (private) receiver
model in the asymptotic and collective-attack
regimes~\cite{lin,kanitschar,yamano}, and Ref.~\cite{navarro}
incorporated trusted detection under coherent attacks via dimension
reduction and marginal-constrained entropy accumulation. Here we
connect trusted heterodyne detection to the Gaussian frame in the
finite-key reduction of Ref.~\cite{lev}. The reduction relates measured outcomes
to the incident field (Figure~\ref{fig:receiver}).

\fig{receiver}{Trusted heterodyne measurement and its private dilation. The source
comparison and parameter-estimation tests act on Bob's observed
heterodyne record $Y$. The photon-number cutoff bounds the incoming
optical mode $B$ before detection. Eve's conditional entropy
calculation retains the unused detector port $F$ inside Bob's
laboratory. The pure-loss beam splitter of transmissivity
$\etad/\vdet$ and ideal heterodyne measurement mathematically
represent the noisy receiver up to outcome rescaling.}{fig:receiver}

\subsection{Protocol structure and composable security criterion}
Before quantum transmission, Alice and Bob fix the block length $n$,
Alice's finite coherent-state constellation, the trusted receiver
parameters, the acceptance-test thresholds, the public reconciliation
and verification maps, and the key-length rule. For each of the $n$
uses of the channel, Alice independently prepares a coherent state
$|\alpha_i\rangle$ and Bob performs heterodyne detection on the
received mode. Eve may apply an arbitrary joint quantum
channel across all $n$ transmitted modes and store her output in a
quantum memory. Alice's and Bob's laboratories are isolated, each
party draws fresh private randomness, and classical communication
occurs over an authenticated public channel so that both parties
observe the same public transcript.

The parties specify a finite set of output lengths and the rule
selecting the publicly announced length. A single length is allowed.
A failed optical test, overflow of the digitizer or failed
verification causes the protocol to abort. On acceptance the parties
apply a fresh public hash to their reconciled strings. The transcript
includes the announced length and the hash seed.

Security is defined in the composable framework~\cite{portmann}. We
compare a single run of the protocol against an ideal
key-distribution resource that reproduces the abort probability and,
conditional on acceptance and the announced key length, outputs an
identical uniformly random key independent of both Eve's quantum
memory and the public transcript. Formally, the protocol is
$\eps$-secure if the trace distance
$\frac{1}{2}\|\rho_{K_A K_B C E}-\rho^{\rm ideal}_{K_A K_B C E}\|_1$
between the subnormalized real and ideal states (weighted by the
probability of acceptance) is at most $\eps$. Throughout,
\emph{distance} denotes half the trace norm.

\subsection{Trusted heterodyne measurement and variance conventions}
We work in complex-amplitude heterodyne units, where an ideal
heterodyne outcome $y\in\mathbb C$ on vacuum has complex second moment
$\E|y|^2=1$ (real and imaginary coordinates each have variance $1/2$).
When quoting channel and receiver benchmarks in shot-noise units
(SNU)~\cite{laudenbach} (vacuum variance $N_0=1$ per quadrature), a
zero-mean, quadrature-symmetric constellation has modulation variance
$V_A=2\E|\alpha|^2$ SNU per quadrature, while channel excess noise
$\xi$ SNU enters complex-amplitude variances as $\xi/2$.

Let $\etad\in(0,1]$ denote Bob's detector quantum efficiency and
$\nuel\ge0$ his electronic noise per balanced homodyne arm in SNU, so
that a vacuum input produces complex heterodyne variance
$\vdet=1+\nuel$ and excess detector noise $\tdet=\vdet-\etad\ge0$.
With respect to the phase-space measure $d^2Y/\pi$, the one-mode
positive operator-valued measure (POVM) element for noisy complex
outcome $Y$ is
\[
 G_Y=\vdet^{-1}\Phi_{\etad/\vdet}^\dagger
 \!\left(|\bar Y/\sqrt{\vdet}\rangle\langle\bar Y/\sqrt{\vdet}|\right),
\]
where $\Phi_{\etad/\vdet}^\dagger$ denotes the Heisenberg-picture
(adjoint) map of a pure-loss channel of transmissivity
$\etad/\vdet$~\cite{yamano}.

\paragraph{Private dilation.}
The conventional thermal beam-splitter model of trusted detector
noise~\cite{lodewyck,laudenbach,lin} admits the effective pure-loss
representation above after rescaling the outcome~\cite{yamano}.
In this representation the incoming mode interacts with a vacuum
ancilla at a beam splitter of transmissivity $\etad/\vdet$.
Bob heterodynes the transmitted arm, multiplies the outcome by
$\sqrt{\vdet}$ and retains the unused port $F$ within his laboratory.
We assume identical independent receiver channels on all modes,
with no access by Eve to the private outputs.

Equivalently, if $y$ is an ideal heterodyne outcome on the incoming
mode, the noisy outcome has the additive-noise law
$Y=\sqrt{\etad}\,y+\zeta$, where $\zeta$ is independent circular
complex Gaussian noise of variance $\tdet$ (so each real coordinate
of $\zeta$ has variance $\sigma^2=\tdet/2=(\vdet-\etad)/2$). Both
descriptions yield identical outcome distributions on every coherent
input $|\alpha\rangle$. Since coherent-state expectation values
determine all Fock-basis matrix elements of a bounded operator, the
two models define the same POVM and therefore induce the same
conditional states for Eve. Nevertheless, trusting that the physical
receiver implements this tensor-product measurement on arbitrary
multi-mode inputs is a stronger physical assumption than checking
agreement on single-mode coherent calibration pulses.

\subsection{Continuous acceptance tests}
Let $V>0$ be the design modulation parameter (corresponding to an
entanglement-based two-mode squeezed vacuum reference with mean
photon number $V$, or $2V$ SNU per quadrature). Following
Ref.~\cite{lev}, define the entanglement-based rescaling factor
$\lambda^2=V/(1+V)$ and Alice's rescaled complex symbol labels
$X_i=\bar\alpha_i/\lambda$, where complex conjugation matches the
entanglement-based coherent-state overlap convention. Let $Y_i$
denote Bob's conjugated complex heterodyne outcome on pulse $i$, and
write empirical block averages as $\langle f\rangle=n^{-1}\sum_{i=1}^n f_i$.
For a real score coefficient $a$ and weight parameter $h\ge a^2$,
acceptance requires the three inequalities
\begin{equation}\label{eq:cuts}
\begin{aligned}
 S&=\langle |Y-aX|^2\rangle+(h-a^2)\langle |X|^2\rangle\le t_S,\\
 E&=\langle |X|^2+|Y|^2\rangle\le t_E,\qquad
 B_{\rm obs}=\langle |Y|^2\rangle\le t_B .
\end{aligned}
\end{equation}
The score $S$ constrains the correlation of the two records.
The joint energy $E$ determines the photon-number cutoff, while
$B_{\rm obs}$ bounds Bob's measured second moment. The source
comparison additionally requires $|Y_i|\le D_{\max}$ for every
sample. For variable lengths the parties fix several values of
$t_S$ in advance and use the same $a,h,t_E,t_B$ throughout.

\section{Finite-resolution heterodyne detection}\label{sec:finite}
Real CV-QKD receivers digitize heterodyne voltages with
analog-to-digital converters (ADCs) of finite range and bit depth.
Earlier discrete-modulation analyses treat finite detector range and
resolution in composable security~\cite{lupo} or use discretized data
for both parameter estimation and key generation~\cite{bauml},
whereas the optical tests in Ref.~\cite[Secs.~3 and~5]{lev} are
formulated for continuous outcomes. Near an acceptance threshold, ADC
rounding can turn a continuous failure into a digitized pass. Below we
give two methods to transfer the continuous tests in~\eqref{eq:cuts}
to digitized records without adding external dithering noise to Bob's
measurements. The first uses a deterministic margin for each cell. The second
bounds the aggregate rounding error by exploiting the receiver's private
Gaussian noise.

\subsection{Deterministic bounds for general quantization cells}
Let $C\subset\mathbb C$ be a measurable ADC quantization cell with
representative midpoint $\widehat Y$. The POVM element for reporting
cell $C$ is exactly $\int_C G_Y\,d^2Y/\pi$. Integrating the
continuous operator bounds of Section~\ref{sec:optical} over $C$
preserves the operator inequality, allowing digital observations to
be bounded directly without identifying the cell representative with the
continuous outcome. The public transcript must still satisfy
the symmetry or domination conditions of Section~\ref{sec:ledger}.

Bob rejects ADC overflow and any cell that lies outside or crosses
the boundary of the comparison disk $|Y|\le D_{\max}$. Suppose every
retained cell satisfies $|Y-\widehat Y|\le r_{\rm cell}$, and define
the empirical mean-squared residual
\[
 R_b(Y)=\frac{1}{n}\sum_{i=1}^n|Y_i-b_i|^2,\qquad
 b=0\ \text{or}\ b=aX .
\]
By the triangle inequality,
\begin{equation}\label{eq:cell}
 R_b(Y)\le\left(\sqrt{R_b(\widehat Y)}+r_{\rm cell}\right)^2 .
\end{equation}
Substituting the right-hand side of~\eqref{eq:cell} for Bob's
empirical energy ($b=0$) and for the correlation residual ($b=aX$),
while keeping $\langle |X|^2\rangle$ and $(h-a^2)\langle |X|^2\rangle$
unchanged, ensures that every digitized pass implies a continuous
pass in~\eqref{eq:cuts}. This
deterministic rule introduces no additional security error, but its
conservative margin of order $r_{\rm cell}$ does not shrink as the
block size $n$ grows.

\subsection{Joint rounding bound for uniform scalar quantization}
A uniform scalar ADC divides each quadrature axis into intervals of
width $w$ and outputs their midpoints. Away from saturation, for an
arbitrary fixed grid offset $\phi\in[0,w)$,
$Q_w(y)=\phi+w(\lfloor (y-\phi)/w\rfloor+1/2)$ (covering mid-riser
$\phi=0$, mid-tread $\phi=w/2$, and arbitrary offset grids). Using the same step width on
both quadratures gives $r_{\rm cell}=w/\sqrt2$.

If the continuous outcome were uniformly distributed within each
quantization interval, the mean-squared rounding error per real
quadrature would equal $\sigma_w^2=w^2/12$. We therefore subtract the uniform-grid
reference correction $2\sigma_w^2$ per complex symbol and define the
bias-corrected estimator
$\widehat R_b=R_b(\widehat Y)-2\sigma_w^2$.
Proposition~\ref{prop:adc} bounds the deviation between
$\widehat R_b$ and the true continuous quantity $R_b(Y)$ across the
entire block, even when the rounding error depends on the input
signal, by using the smoothing effect of the receiver's private
Gaussian noise.

\begin{proposition}[Joint transfer of the optical tests]\label{prop:adc}
Assume the trusted product receiver of Section~\ref{sec:protocol}
with per-quadrature Gaussian detector noise variance
$\sigma^2=(\vdet-\etad)/2>0$. Fix a loose residual cap $B_0>0$ and a
tail parameter $U>0$. Set $\sigma_w^2=w^2/12$ and
\begin{equation}\label{eq:margin}
 r_n=\left(\sqrt{8\sigma_w^2 B_0}+w^2/4\right)\sqrt{U/n},
 \quad \lambda_0=\sqrt{\frac{U}{2nB_0\sigma_w^2}},
 \quad \sigma_*^2=\frac{\sigma^2}{1+4\sigma^2\sigma_w^2\lambda_0^2}.
\end{equation}
Except on an exceptional event of probability at most
\begin{equation}\label{eq:adcerror}
 \eps_{\rm dig}=6e^{-U}
       \left(1+\frac{2q_*}{1-q_*}\right)^{2n},
 \qquad q_*=\exp(-2\pi^2\sigma_*^2/w^2),
\end{equation}
both choices $b=0$ and $b=aX$ simultaneously satisfy
\[
 R_b(Y)\le B_0\quad\Longrightarrow\quad
 |\widehat R_b-R_b(Y)|\le r_n
\]
on all records without ADC saturation. This probability bound holds
before any decision to accept the block.
\end{proposition}

\paragraph{Application to the acceptance tests.}
The parties first check that all cells lie within the comparison disk.
They use~\eqref{eq:cell} to verify $R_b(Y)\le B_0$ for both
$b=0$ and $b=aX$. For the
parameter-estimation tests in~\eqref{eq:cuts}, they replace each
$R_b(Y)$ by $\widehat R_b+r_n$ and leave all terms involving Alice
unchanged. Outside the single exceptional event of probability at
most $\eps_{\rm dig}$, all three tests involving Bob transfer
simultaneously from digitized to continuous outcomes. Because the
bound is uniform over thresholds once $a$ is fixed, the same margin
$r_n$ also covers every score band in Section~\ref{sec:bands}.
Appendix~\ref{app:adc} gives the proof of Proposition~\ref{prop:adc}.

\paragraph{Numerical example with 16-bit quantization.}
Take a 16-bit uniform ADC with step width $w=2^{-11}$ per quadrature
(full-scale span $32$). Reject saturation and require
$|\widehat Y|+w/\sqrt2\le D_{\max}=8$ for every retained cell.
This sufficient condition places the entire cell inside the comparison
disk. For block length $n=10^{12}$,
detector parameters $\etad=0.60$ and $\vdet=1+10^{-1.5}$, loose cap
$B_0=1.05$, and tail parameter $U=480$, the uniform-grid correction
subtracted per complex mode is $2\sigma_w^2\simeq3.974\cdot10^{-8}$.
The remaining statistical margin $r_n$ is below $8.96\cdot10^{-9}$
with exceptional-event probability $\eps_{\rm dig}<10^{-200}$.
Figure~\ref{fig:cells} contrasts this $1/\sqrt n$ scaling against the
fixed worst-case margin of~\eqref{eq:cell}.

\fig{cells}{The left panel shows how a uniform scalar ADC quantizer maps each continuous
quadrature interval to its midpoint. The right panel compares the margins for a 16-bit quantizer
at $R_b(\widehat Y)=1$. The deterministic worst-case margin
from~\eqref{eq:cell} remains constant with block length, whereas the
joint rounding margin after subtracting the reference correction $2\sigma_w^2$
decreases as $1/\sqrt n$. The tighter margin relies on the private
Gaussian receiver noise and adds the error probability
$\eps_{\rm dig}$ in~\eqref{eq:adcerror}.}{fig:cells}

\section{Optical tests and Gaussian reduction}\label{sec:optical}
To incorporate trusted detection into the Gaussian de Finetti
reduction, we map each test on Bob's noisy heterodyne data back to an
equivalent operator acting on the optical modes just before
detection---the Heisenberg-picture \emph{pullback} through the
receiver channel. This preserves the photon-number cutoff and
Gaussian-frame exclusion structure of Ref.~\cite{lev} while updating
their numerical exponents for $\etad$ and $\vdet$.

\subsection{Detector pullback and physical photon-number cutoff}
Consider a virtual two-mode Gaussian component with pre-detector
(physical) second moments
$(A,B,z)=(\E|X|^2,\E|y|^2,\E\bar X y)$ in complex-amplitude units,
where $y$ denotes the ideal heterodyne outcome on the incoming mode
$B$. Passing through the noisy receiver
$Y=\sqrt{\etad}\,y+\zeta$ maps these physical moments to the measured
moments $(A,\etad B+\tdet,\sqrt{\etad}\,z)$. For any fixed $(x,y)$
and exponential weight parameter $s>0$, averaging the quadratic score
weight over the circular Gaussian detector noise $\zeta$ by
completing the square gives
\begin{align*}
 \E_\zeta e^{-s(|Y|^2+h|x|^2-2a\Re(\bar xY))}
 &=\frac{\exp[-s'(|y|^2+h'|x|^2-2a'\Re(\bar xy))]}{1+s\tdet},\\
 (s',h',a')&=\left(\frac{s\etad}{1+s\tdet},\,
 \frac{h+s\tdet(h-a^2)}{\etad},\,\frac{a}{\sqrt{\etad}}\right).
\end{align*}
Consequently, an exponential test evaluated on Bob's actual noisy
outcomes $Y$ directly constrains the physical pre-detector Gaussian
parameters $(A,B,z)$.

For the joint energy test $\langle |X|^2+|Y|^2\rangle\le t_E$ with
exponential weight parameter $\gamma>0$, integrating
$e^{-\gamma(|x|^2+|Y|^2)}$ against the ideal heterodyne POVM on mode
$A$ and the trusted POVM $G_Y$ on mode $B$ produces the diagonal
one-mode-pair operator
\[
 (1+\gamma)^{-N_A-1}\otimes
 (1+\vdet\gamma)^{-1}
 \left(\frac{1+\tdet\gamma}{1+\vdet\gamma}\right)^{N_B},
\]
where $N_A$ and $N_B$ are the photon-number operators on modes $A$
and $B$. Indeed, the ideal radial heterodyne integral is diagonal in
the Fock basis with weights $(1+\gamma)^{-k-1}$, and the pure-loss
adjoint $\Phi_{\etad/\vdet}^\dagger$ maps $u^{N_B}$ to
$(1-\etad/\vdet+\etad u/\vdet)^{N_B}$. Let $\kappa_E$ bound the
per-mode logarithmic source-comparison overhead for this test
(comparing Alice's discrete constellation to the continuous Gaussian
reference). Projecting the pre-measurement optical state onto the
subspace of total physical photon number $N_A+N_B\le K_E$ before
applying the acceptance measurement then incurs a squared
Hilbert--Schmidt error bounded by
\begin{equation}\label{eq:cutoff}
 q_E\le \frac{\exp[n(\gamma t_E+\kappa_E)]}
 {[(1+\gamma)(1+\vdet\gamma)]^n}
 \left(\frac{1+\tdet\gamma}{1+\vdet\gamma}\right)^{K_E+1}.
\end{equation}
Because the cutoff acts as a projection onto the low-photon subspace,
its tail error is controlled by the slower-decaying of the two
per-photon weights in the operator above. For ideal detection
($\etad=\vdet=1$, $\tdet=0$), both weights equal $(1+\gamma)^{-1}$.
With a nonideal trusted receiver, Bob's per-photon weight
$(1+\tdet\gamma)/(1+\vdet\gamma)$ decays more slowly. For small
$\gamma$, its negative logarithm is $\etad\gamma+O(\gamma^2)$, so
each incoming photon on Bob's side contributes only about $\etad$
times the ideal exclusion exponent. The physical cutoff must account for this change in the decay rate.

\paragraph{Covariance under passive mode rotations.}
The Gaussian de Finetti reduction in Ref.~\cite{lev} exploits
symmetry under passive linear-optical unitaries mixing the $n$
modes. Identical receiver beam splitters across all $n$ pulses
commute with the same passive mixing applied jointly to the signal
and vacuum-ancilla inputs, and the $n$-mode vacuum state is invariant
under passive unitaries. Rotating the incoming modes therefore
rotates the measured heterodyne record and the unused private ports
together, with the latter rotation acting solely on Bob's private
system. Equivalently, the pulled-back quadratic test above is
invariant under simultaneous passive mixing of the $X$ and $Y$
records in the conjugated convention. Both properties require a
stationary detector response $(\etad,\nuel)$ across the block.

\subsection{Exclusion of incompatible Gaussian components}
Following Ref.~\cite[Secs.~4.2--4.4]{lev}, we first average the
truncated optical state over a finite ensemble of passive rotations
representing the Haar average. The recovery map undoes the rotations
on the measurement vectors and sums over the rotation index. The
Gaussian frame expresses the invariant purification of the averaged
state as a continuous integral
(synthesis) over virtual i.i.d.\ two-mode Gaussian states
parameterized by their physical complex covariance matrix
$\Sigma=\left(\begin{smallmatrix}A & z\\ \bar z & B\end{smallmatrix}\right)$
of $(X,y)$. A naive Cauchy--Schwarz estimate of the test-passing
error for incompatible components would multiply the error by the
total normalizing mass of the Gaussian frame. To avoid that large
factor, we extend the weighted change of variables of
Ref.~\cite[Appendix~A.4]{lev} to the trusted receiver, weighting each
Gaussian component individually.

For each of the two remaining optical tests in~\eqref{eq:cuts}
(score and Bob's energy), let $Q(x,Y)$ denote its
one-mode quadratic form including an exponential weight parameter
$s>0$, and let $\tau$ be its empirical threshold. Assume that Alice's
discrete source admits the normalized analysis map $\mathcal L$ of
Ref.~\cite[Eq.~(3.1)]{lev} and satisfies a pointwise comparison
against the virtual heterodyne test on the comparison disk
$|Y|\le D_{\max}$ at logarithmic cost $\kappa$ per mode. The
test-passing POVM element on the virtual two-mode space is then
bounded in operator order by the integrated POVM element weighted by
$\exp(P-\sum_{i=1}^n Q_i)$, where $P=n(s\tau+\kappa)$. The test-specific cost
$e^{n\kappa}$ differs from the unweighted discrete-to-Gaussian source
factor $\F=\|\mathcal L\|^{2n}$ entering the overall reconstruction.

Write the detector pullback of the exponential test weight as
$\E_\zeta e^{-Q(x,Y)}=k^{-1}e^{-Q'(x,y)}$ and let $C'$ be the
$2\times2$ Hermitian matrix defining the pulled-back quadratic form
$Q'(x,y)$. For a virtual Gaussian component with physical complex
covariance $\Sigma$, define
$D'=\det(I+\Sigma C')$ and $J'=(1+C'_{11})(1+C'_{22})$.
Gaussian integration shows that the corresponding measured
determinant is $D=kD'$. In the Gaussian frame of
Ref.~\cite[Appendix~A.4]{lev}, for $n>4$ the per-component exclusion
denominator is
\begin{equation}\label{eq:den}
 G(D)=k^n(J')^2(D')^{n-4}.
\end{equation}
To derive~\eqref{eq:den}, observe that for the ideal pulled-back test
the affine change of frame parameter translates the $(1,1)$ entry
coupling modes $A$ and $B$ by $-C'_{12}$ and rescales the first row
and column by $(1+C'_{11})^{-1/2}$ and $(1+C'_{22})^{-1/2}$. Its real
Jacobian is $(J')^{-2}$, and the ratio of new to old matrix-ball
determinants is $D'/J'$. Because the frame's invariant measure
carries the inverse fourth power of that determinant, it transforms
by $(J')^2/(D')^4$. Dividing the squared Gaussian overlap $(D')^{-n}$
and the detector normalization $k^{-n}$ by this measure Jacobian
when transforming the coefficient norm yields $1/G(D)$.
The full frame contraction therefore bounds the squared norm of the
weighted synthesis by the integral of the squared frame coefficients
divided by $G(D)$.

For a chosen margin $u>0$, we exclude every virtual Gaussian
component satisfying $\ln G(D)\ge P+u$. The squared norm of the
excluded region after passing the test is then at most $e^{-u}$ times
its coefficient mass prior to the embedding factor.
We write $\mathcal G$ for the intersection of the truncated frame
domain with the two surviving regions
\[
  \ln G_S(D_S)<P_S+u_S,\qquad \ln G_B(D_B)<P_B+u_B.
\]
Here the subscripts specify the quadratic form, exponential
parameter and source comparison used in each test. The joint energy
test has already entered through~\eqref{eq:cutoff}.

\paragraph{Operator notation.}
We use separable Hilbert spaces and finite public and raw-key alphabets.
Continuous measurement records are integrated against their outcome measures.
A Hilbert--Schmidt operator $A$ is called an \emph{amplitude} of a
positive trace-class operator $\rho$ if $\rho=AA^\dagger$. It plays
the role of a matrix square root or purification whose columns can
carry hidden classical registers. We write $P\preceq Q$ when $Q-P$ is
positive semidefinite, $A^\dagger$ for the adjoint of $A$, and
$\|\cdot\|_1$, $\|\cdot\|_2$ for the trace and Hilbert--Schmidt
norms, respectively. Here $0<\theta<1$ parameterizes the R\'enyi
moment order $1+\theta$.

\subsection{Private detector output in Eve's conditional moment}\label{sec:port}
For a virtual component let $\rho_E$ denote Eve's marginal and
$\rho_{E|b}$ her normalized state conditional on the rescaled outcome
$b$. The leakage used below is defined by the Petz moment
\[
 2^{\theta b_{\rm P}(\theta)}
 =\E_b\Tr\bigl[\rho_{E|b}^{1+\theta}\rho_E^{-\theta}\bigr],
\]
where the inverse is taken on the support of $\rho_E$. Since
$\rho_E=\E_b\rho_{E|b}$, this support contains the support of
$\rho_{E|b}$ for almost every outcome.
The fractional power acts on the state conditional on the
\emph{measured} outcome. Averaging over the receiver noise after taking the power would in general give a different moment.

Fix a virtual two-mode Gaussian component $\rho_{AB}$ (where $A$ and
$B$ denote the incoming optical modes) and let Eve hold its
purification on $E$. Apply the pure-loss beam splitter unitary $U$ of
Figure~\ref{fig:receiver} (transmissivity $\etad/\vdet$) to mode $B$
and a vacuum ancilla mode $F$, leaving mode $A$ untouched, and
perform ideal heterodyne detection on the transmitted arm at rescaled
outcome $b=Y/\sqrt{\vdet}$. Because the post-measurement state on the
joint system $AFE$ is pure, Eve's conditional state $\rho_{E|b}$ has
the same nonzero spectrum as the two-mode marginal $\sigma_b$ on
$AF$. Writing the Schmidt decomposition across $AF:E$, the amplitude
of Eve's conditional state maps the conjugate Hilbert space
$\overline{AF}$ to $E$. Because Alice's source comparison acts as
$\mathcal L\otimes I_F$, its operator norm remains $\|\mathcal L\|$.
The conditional spectrum in this representation is that of the joint system $AF$.

For the outcome-independent reference $\rho_E$, the Petz moment
takes the optical form
\begin{equation}\label{eq:trustedmoment}
 2^{\theta b_{\rm P}(\theta)}
 =\int\Tr\!\left[
 U(\rho_{AB}^{1-\theta}\otimes |0\rangle\langle0|)U^\dagger
 (\sigma_b^\theta\otimes|\bar b\rangle\langle\bar b|)
 \right]\frac{d^2 b}{\pi}.
\end{equation}
To verify~\eqref{eq:trustedmoment}, expand the initial purification
across $AB:E$ with eigenpairs $(\lambda_i,e_i)$ on $E$, and expand
the post-measurement pure state across $AF:E$ with eigenpairs
$(\mu_j,u_j)$ on $E$. If $g(b)$ is the outcome probability density,
the squared overlap of the corresponding optical eigenvectors after
projection onto $|\bar b\rangle$ equals
$g(b)\mu_j|\langle e_i,u_j\rangle|^2/\lambda_i$ on the support.
Multiplying by $\lambda_i^{1-\theta}\mu_j^\theta$ and summing over
$i,j$ reproduces $g(b)\Tr[\rho_E^{-\theta}\rho_{E|b}^{1+\theta}]$.
In the ideal-detector limit $\etad=\vdet=1$, mode $F$ remains in the
vacuum state and factors out, recovering the one-mode calculation of
Ref.~\cite[Appendix~B]{lev}.

\paragraph{Closed-form Gaussian evaluation.}
In SNU quadrature units (vacuum covariance $I_2$ per mode), a
zero-mean two-mode Gaussian state $\rho_{AB}$ with physical moments
$(A,B,z)$ and phase-aligned correlation $z=|z|\ge0$ has covariance
matrix
\[
 V_{AB}=\begin{pmatrix}(2A-1)I_2 & 2|z|Z\\
 2|z|Z & (2B-1)I_2\end{pmatrix},
 \qquad Z=\operatorname{diag}(1,-1).
\]
For any zero-mean Gaussian state $\omega$ with symplectic
eigenvalues $\nu_k\ge1$ and thermal ratios
$r_k=(\nu_k-1)/(\nu_k+1)$, raising $\omega$ to a power $p>0$
preserves its symplectic frame, maps each ratio $r_k\mapsto r_k^p$
(so $\nu_k\mapsto(1+r_k^p)/(1-r_k^p)$, with pure modes $r_k=0$
remaining at $\nu_k=1$), and yields trace
$\Tr(\omega^p)=\prod_k(1-r_k)^p/(1-r_k^p)$ (taking the factor to be
$1$ when $r_k=0$). Passing $V_{AB}$ together with a vacuum ancilla
mode $F$ through the beam splitter of transmissivity $\etad/\vdet$
on $(B,F)$ produces a three-mode covariance on $(AF,B_{\rm out})$
with block form
$\bigl(\begin{smallmatrix}V_R & C\\ C^\top & V_b\end{smallmatrix}\bigr)$,
giving heterodyne outcome covariance $W=V_b+I_2$, mean gain
$K=CW^{-1}$, and conditional covariance $V_c=V_R-CW^{-1}C^\top$ on
$AF$. Let $(W_t,K_t,V_{c,t})$ be the corresponding blocks obtained
from the normalized covariance of $\rho_{AB}^{1-\theta}$, and let
$V_{c,\theta}$ be the normalized covariance of $\sigma_b^\theta$
(which is independent of $b$). Performing the Gaussian trace
overlap on $AF$ and integrating over the outcome yields
\begin{equation}\label{eq:trusteddet}
 2^{\theta b_{\rm P}(\theta)}
 =\frac{4\Tr(\rho_{AB}^{1-\theta})\Tr(\sigma_b^\theta)}
 {\sqrt{\det\!\left(V_{c,t}+V_{c,\theta}
 +(K_t-K)W_t(K_t-K)^\top\right)}}.
\end{equation}
At $\etad=\vdet=1$, mode $F$ decouples in vacuum and contributes a
factor $2$ to the denominator, recovering the one-mode overlap of
Ref.~\cite[Appendix~B]{lev}.

\subsection{Outcome-independent smoothing and reconstruction}\label{sec:smoothing}
Write $b_{\rm P}(\omega,\theta)$ for the value obtained from
\eqref{eq:trustedmoment} at component $\omega$. Choose a uniform
upper bound $b_{\rm P}\geq\sup_{\omega\in\mathcal G}
b_{\rm P}(\omega,\theta)$ and set
\begin{equation}\label{eq:baseline-smoothing}
 R=2^{n b_{\rm P}}\delta^{-1/\theta},\qquad 0<\delta<1.
\end{equation}
We recall the smoothing argument of Ref.~\cite[Secs.~4.2--4.5]{lev}
to specify its normalization and its dependence on the private
detector output. For a fixed component, let $\sigma=\rho_E^{\otimes n}$
and let $A$ be an amplitude of the normalized state conditional on
the measured block. In an eigenbasis of $\sigma$ with eigenvalues
$\lambda_i$ and a right singular basis of $A$, write
$A_{ij}=\sqrt{\mu_j}V_{ij}$, where $V$ is a partial isometry.
On the support of the reference the Sylvester filter is
\[
  F_{ij}=\frac{R\lambda_i}{R\lambda_i+\mu_j}A_{ij}.
\]
Null columns are set to zero. To see the operator bound, write
$((R\sigma)^{-1/2}F)_{ij}$ as $V_{ij}$ multiplied by
\[
 \frac{\sqrt{R\lambda_i\mu_j}}{R\lambda_i+\mu_j}
 =\int_0^\infty
 \sqrt{R\lambda_i}\,e^{-tR\lambda_i}
 \sqrt{\mu_j}\,e^{-t\mu_j}\,dt .
\]
Each of the two functions in this inner product has squared
$L^2$ norm $1/2$ for positive eigenvalues. Applying Cauchy--Schwarz
in $t$ to a matrix element between unit vectors and using
$\|V\|\le1$ bounds the operator norm by $1/2$. Consequently
$FF^\dagger\preceq R\sigma/4$. Moreover, since
$(x/(1+x))^2\le x^\theta$ for $x\ge0$,
\[
 \E\|A-F\|_2^2
 \le R^{-\theta}\E\Tr[(AA^\dagger)^{1+\theta}\sigma^{-\theta}]
 =R^{-\theta}2^{n\theta b_{\rm P}(\omega,\theta)}
 \le\delta .
\]
The expectation is over the measured block in one virtual product
component. The factorization used here imposes no independence
condition on the physical attack.

Let $q$ denote the number of orthogonal frame embeddings, $f_*>0$
the lower frame bound on the truncated subspace, and $T_\mu$ the
total mass of the truncated Gaussian frame. Set
$C_q=T_\mu/(qf_*)$. We require that the reconstruction before trace capping
yield comparison amplitudes $G_{c_0x}$ for public observation $c_0$
and raw word $x\in\{0,1\}^m$, with a common column space, such that
\[
 G_{c_0x}G_{c_0x}^\dagger\preceq
 2^{-m}R_{c_0},\qquad
 \sum_{c_0}\Tr R_{c_0}
 \leq C_q\mathcal F_A R/4.
\]
For a surviving frame region with squared coefficient mass $w_{\rm surv}$, the
inherited squared smoothing error bound is $qf_*C_q\mathcal F_Aw_{\rm
surv}\delta$. This frame-mass factor is needed before summing regions. Since
$qf_*w_{\rm surv}\leq1$, the aggregate bound is $C_q\mathcal F_A\delta$.

The private port does not increase the source comparison norm.
When the $n$ receiver dilations are applied, the source label vectors
$l_{\mathbf i}$, defined by the rows of $\mathcal L^{\otimes n}$, act as
$l_{\mathbf i}\otimes I_{F'}$ on Alice's conjugate
space and the conjugate space $F'=\overline{F^{\otimes n}}$ of the private ports. Thus
\[
 \sum_{\mathbf i}|l_{\mathbf i}\rangle\langle l_{\mathbf i}|
       \otimes I_{F'}
 \preceq \mathcal F_A I
\]
under the same source comparison bound as in the ideal receiver
proof. After contraction with a label the smoothed amplitude may be regarded as an operator from
the private-port space to Eve's space. Indeed, for any residual amplitude $D$ and label insertion
$L_{\mathbf i}=|l_{\mathbf i}\rangle\otimes I_{F'}$, the preceding
inequality gives
\[
  \sum_{\mathbf i}(D L_{\mathbf i})(D L_{\mathbf i})^\dagger
       \preceq\F DD^\dagger .
\]
Taking the trace and integrating over outcomes bounds the squared
error after the label contraction. The same inequality applied to
the smoothed amplitudes preserves the operator bound with the
source factor $\F$.

The spectral formula implies covariance under right unitaries. If $W$ acts on amplitude columns, then
$F(AW)=F(A)W$. Identical receiver beam splitters on each mode
commute with passive mode mixing applied jointly to the signal and
vacuum-ancilla blocks. The $n$-mode vacuum is invariant under that
mixing. Consequently the induced unitary on the private ports is
independent of the Gaussian component, and cancels in
$F F^\dagger$ as well as in Hilbert--Schmidt norms. These facts
preserve the passive symmetry used in the inherited frame
reconstruction.

For continuous-output heterodyne measurements under the trusted
receiver, the measured marginal density $g_{B_m}(Y)$ of each virtual
Gaussian component remains an isotropic circular Gaussian of second
moment $B_m=\etad B+\tdet\ge1$, and the private-port unitaries
cancel as shown above. For the multidimensional reconciliation map
of Ref.~\cite[Secs.~2 and~4.1]{lev}, the probability of each
finite-precision public message under this isotropic density is
independent of the raw word before acceptance restrictions. This
preserves the initial operator domination for continuous outcomes. For a concrete
digitized protocol, however, grouping records into finite ADC cells
and applying a general reconciliation map must preserve the
common-column amplitude representation and the stated domination. A
bound on the number of later public messages controls their
disclosure cost, but does not by itself prove this initial
domination. We therefore state that condition explicitly and do not
assume a particular decoder.

\section{Direct privacy amplification}\label{sec:direct}
The analysis of Ref.~\cite[Secs.~4.2--4.5]{lev} first bounds the
trace distance to a reconstructed state and then applies hashing.
For a squared Hilbert--Schmidt error $\Delta$, this order of
operations incurs a penalty of order $\sqrt{\Delta}$. We apply the
centered hash map to the mixed products of the actual and comparison
amplitudes before estimating their trace norms.

Let $x$ denote the raw bit string to be hashed and $c$ the complete
public transcript prior to privacy amplification, including
reconciliation and verification messages. Restrict attention to
accepted blocks on which Alice's and Bob's reconciled strings agree.
In each block $(c,x)$, factor Eve's unnormalized conditional state as
$A_{cx}A_{cx}^\dagger$, where the squared Hilbert--Schmidt norm
$\|A_{cx}\|_2^2$ equals the probability of block $(c,x)$. Because
some protocol runs abort or disagree, $\sum_{c,x}\|A_{cx}\|_2^2\le1$.
Any classical information hidden from Eve may occupy separate columns
of $A_{cx}$.

\begin{theorem}[Direct extraction from an amplitude comparison]\label{th:direct}
Suppose $\sum_{c,x}\|A_{cx}\|_2^2\le1$. Let $G_{cx}$ be comparison
amplitudes with the same input and output spaces as $A_{cx}$
satisfying
\begin{equation}\label{eq:dom}
 \sum_{c,x}\|A_{cx}-G_{cx}\|_2^2\le\Delta,\qquad
 G_{cx}G_{cx}^\dagger\preceq R_c,\qquad
 \sum_c\Tr R_c\le\Lambda
\end{equation}
for positive trace-class operators $R_c$. Choose an independent
public hash function $h$ with $M=2^\ell$ outputs and exact collision
probability $\Pr[h(x)=h(x')]=1/M$ for every distinct pair $x\ne x'$.
If $M\Lambda\le\pa^2$, then the trace distance between the hashed key
and a uniform $\ell$-bit key independent of the transcript, hash
seed, and Eve, preserving their joint marginal, is at most
\begin{equation}\label{eq:direct}
 \Delta+\tfrac12\pa(1+\sqrt\Delta).
\end{equation}
No normalization of the comparison amplitudes $G_{cx}$ is required.
\end{theorem}

For a given transcript $c$, the same operator $R_c$ must dominate
every raw word. Its trace contributes only once to $\Lambda$.
This is the property that permits extraction in the presence of
public disclosures.

\begin{proof}
Define the centered hash kernel $d_{hyx}=\mathbf1_{h(x)=y}-1/M$,
which measures the deviation of the hash output from uniform. For any
square-summable family of amplitudes $U_{cx}$, we first establish the
mixed-term hashing bound
\begin{equation}\label{eq:mixed}
 \tfrac12\E_h\sum_{c,y}\Big\|\sum_x d_{hyx}G_{cx}U_{cx}^\dagger\Big\|_1
 \le\tfrac12\sqrt{M\Lambda\sum_{c,x}\|U_{cx}\|_2^2}.
\end{equation}
By Douglas's factorization lemma, $G_{cx}=\sqrt{R_c}K_{cx}$ for a
contraction $K_{cx}$ (defined as the adjoint of the continuous
extension of $\sqrt{R_c}v\mapsto G_{cx}^\dagger v$, set to zero on
the orthogonal complement). Applying the Schatten H\"older inequality
bounds each trace norm by $\sqrt{\Tr R_c}$ times the Hilbert--Schmidt
norm of $\sum_x d_{hyx}K_{cx}U_{cx}^\dagger$. Applying
Cauchy--Schwarz over $(h,c,y)$ gives a first squared factor at most
$M\Lambda$. For the second factor, the exact collision identity gives
\[
 \E_h\sum_y d_{hyx}d_{hyx'}=
 \Pr[h(x)=h(x')]-1/M=(1-1/M)\mathbf1_{x=x'} .
\]
All cross terms $x\ne x'$ vanish identically, and
$\|K_{cx}U_{cx}^\dagger\|_2\le\|U_{cx}\|_2$, proving~\eqref{eq:mixed}
(and the same bound for adjoint products $U_{cx}G_{cx}^\dagger$).
Exact equality in the collision probability is essential in this cancellation. An
inequality $\Pr[h(x)=h(x')]\le1/M$ would leave cross terms of unknown
sign.

Now write the residual amplitude as $W=A-G$ and expand each block
using the exact identity
\[
 AA^\dagger=GA^\dagger+WG^\dagger+WW^\dagger .
\]
Because the centered hash map is linear, applying~\eqref{eq:mixed} to
the first two terms contributes at most $\pa/2$ and $\pa\sqrt\Delta/2$,
respectively. For the quadratic residual $WW^\dagger$, the trace
distance between two positive outputs of equal trace is at most that
trace, which sums over $(c,x)$ to at most $\Delta$. Since the
centered hash uses the exact marginal of $AA^\dagger$, summing the
three contributions yields~\eqref{eq:direct}.
\end{proof}

\paragraph{Exact collision property of Toeplitz hashing.}
Privacy amplification in CV-QKD typically uses a binary
$\ell\times m$ Toeplitz matrix whose $m+\ell-1$ diagonals are drawn
independently and uniformly at random~\cite{tomamichel}. This family
satisfies the exact collision identity $\Pr[h(x)=h(x')]=2^{-\ell}$:
for any nonzero difference vector $x\oplus x'$, its first nonzero
coordinate selects one fresh random diagonal in each successive row,
forming a full-rank triangular linear system of rank $\ell$.
Rejecting the all-zero seed or conditioning the Toeplitz matrix on
having full rank alters the collision probabilities and violates the
exact equality required by Theorem~\ref{th:direct}.

\fig{extraction}{Effect of moving the reconstruction cross terms
inside privacy amplification. The horizontal axis gives the negative
base-10 logarithm $-\log_{10} e$ of the error budget $e$ allocated to
the reconstruction residual alone. The left panel gives sufficient squared-error
allowances $\Delta$. The right panel gives the resulting smoothing cost at fixed
R\'enyi order $\theta=4\cdot10^{-4}$ with common terms removed,
comparing direct extraction against triangle-inequality replacement
before hashing.}{fig:pa}

\paragraph{Admissible reconstruction error.}
To quantify the improvement over state replacement before hashing,
consider replacing $AA^\dagger$ by $GG^\dagger$ first. Their
difference is $AW^\dagger+WA^\dagger-WW^\dagger$, whose total trace
norm is bounded via Cauchy--Schwarz by $2\sqrt\Delta+\Delta$. By
contractivity of trace distance, the same bound applies after
subtracting the ideal uniform output, while hashing $GG^\dagger$
costs at most $\pa(1+\sqrt\Delta)/2$ by~\eqref{eq:mixed}. Setting
aside the common hashing term, a target residual error budget $e$
permits squared reconstruction errors
\[
 \Delta_{\rm replace}=\frac{e^2}{(1+\sqrt{1+e})^2},
 \qquad \Delta_{\rm direct}=e .
\]
The capped-state trace-distance bound in Lemma~A.1 of Ref.~\cite{lev}
exhibits the same $\sqrt{\Delta}$ scaling as $\Delta_{\rm replace}$.
When smoothing consumes the residual budget, the part of the
smoothing cost that depends on $\Delta$ is $\bits(1/\Delta)/\theta$,
where $\theta$ is the R\'enyi order parameter of
Section~\ref{sec:smoothing}. At $e=10^{-80}$ and
$\theta=4\cdot10^{-4}$, direct extraction reduces this contribution
from $1\,333\,771$ to $664\,386$ bits per block
(Figure~\ref{fig:pa}). The increased allowance can also be assigned
to the optical exclusion terms. At fixed test thresholds, a smaller
exclusion margin $u$ reduces the compatible region and hence can
reduce the leakage supremum.

\section{Composable fixed and variable key lengths}\label{sec:ledger}
We combine the optical comparison, outcome-independent smoothing,
and direct privacy amplification. The theorem is conditional on the
reconstruction bounds stated in this section. This formulation
isolates the quantum reduction from the choice of reconciliation
algorithm.

\paragraph{Fixed-length reconstruction hypotheses.}
Use the cutoff error bound $q_E$ in~\eqref{eq:cutoff}. Partition
the truncated frame by the first failed compatibility condition,
testing Bob's energy first and the score second. Write $w_B,w_S,w_G$
for the squared coefficient masses on these two excluded regions
and on the surviving region. Following the reconstruction of
Ref.~\cite[Secs.~4.2--4.5]{lev} before trace capping, let $A$,
$A_{\rm cut}$ and $G$ denote the actual, truncated and smoothed
comparison amplitudes before subsequent disclosures. Assume a common
choice of record columns throughout, including the recovery indices and
private detector ports, such that
\[
 A-A_{\rm cut}=E_{\rm cut},\qquad \|E_{\rm cut}\|_2^2\le q_E,\qquad
 A_{\rm cut}-G=E_B+E_S+E_G .
\]
The two exclusion residuals and the smoothing residual must satisfy
\[
 w_B+w_S+w_G\le (q f_*)^{-1},\qquad
 \|E_j\|_2^2\le q w_j e^{-u_j}\quad(j=B,S),\qquad
 \|E_G\|_2^2\le q f_* C_q\F w_G\delta .
\]
Here and below the squared norms include summation over classical
records. The smoothing term is proportional to the coefficient
mass of the surviving region. This dependence is needed when
the excluded and surviving contributions are summed.
Finally, for an $m$-bit raw
word $x$ and initial public observation $c_0$, assume the blocks
of this same $G$ satisfy
\[
 G_{c_0x}G_{c_0x}^\dagger\preceq2^{-m}R_{c_0},
 \qquad \sum_{c_0}\Tr R_{c_0}\leq C_q\mathcal F_A R/4,
\]
where $R$ is fixed by Eq.~\eqref{eq:baseline-smoothing}. All
subsequent classical processing is applied to common record columns
of the actual and comparison amplitudes. Bob's raw word $x$ is
fixed at this stage and remains the input to the final hash.
Classical processing may split or restrict columns while preserving
$x$. Any messages used to evaluate or certify the joint score must
be included in $c_0$ with the stated domination or counted among
the subsequent disclosures.

Define the total squared reconstruction error bound
\begin{equation}\label{eq:delta}
 \Delta=\left(\sqrt{q_E}+
 \sqrt{\frac{e^{-u_S}+e^{-u_B}}{f_*}
               +C_q\mathcal F_A\delta}\right)^2.
\end{equation}
Indeed, by the triangle inequality and Cauchy--Schwarz,
\[
 \|E_B+E_S+E_G\|_2^2
 \le q(w_B+w_S+w_G)
       \bigl(e^{-u_B}+e^{-u_S}+f_* C_q\F\delta\bigr).
\]
Adding the cutoff residual in norm gives~\eqref{eq:delta}.
No orthogonality of the three synthesized amplitudes is assumed.

\begin{theorem}[Composable fixed-length key]\label{th:key}
Suppose the fixed-length reconstruction hypotheses hold. For each
initial public observation $c_0$ and fixed independent public coins,
let there be at most $2^d$
possible additional reconciliation transcripts before verification.
Alice and Bob freeze their reconciled $m$-bit words before an
independent two-universal verification check. Bob sends one
$r$-bit tag. Alice announces whether the tags agree. On agreement
the parties apply a fresh independent exact-collision hash, and on
disagreement they abort.
Let $K=m-d$. If an integer $\ell$ satisfies
\begin{equation}\label{eq:key}
 0\leq\ell\leq K-r-nb_{\rm P}
 -\log_2(C_q\mathcal F_A)
 -\frac{\log_2(1/\delta)}{\theta}
 +2-2\log_2(1/\varepsilon_{\rm PA}),
\end{equation}
then the one-attempt composable trace distance is at most
\[
 \varepsilon_{\rm auth}+\varepsilon_{\rm ext}+2^{-r}
 +\Delta+\frac{\varepsilon_{\rm PA}}{2}(1+\sqrt\Delta).
\]
Here $\varepsilon_{\rm auth}$ and $\varepsilon_{\rm ext}$ bound the
increases in the full security distance due to imperfect authentication
and physical-device replacement, respectively. Net key expansion
additionally subtracts the secret key consumed for authentication.
\end{theorem}

\begin{proof}
For fixed coins each transcript restricts the common record
columns. The restriction preserves domination because it removes
positive summands from $G_{c_0x}G_{c_0x}^\dagger$. Summing the
squared residuals over the disjoint restrictions cannot increase
their total. Replicating $2^{-m}R_{c_0}$ over at most $2^{d+r}$
transcripts and averaging over the coins, the total dominating
trace in Theorem~\ref{th:direct}
is at most
\[
 \Lambda=2^{d+r-m}C_q\mathcal F_A R/4.
\]
The direct extraction condition $2^\ell\Lambda\leq
\varepsilon_{\rm PA}^2$ is equivalent to
Eq.~\eqref{eq:key}, using
$\log_2R=nb_{\rm P}+\log_2(1/\delta)/\theta$.
The probability that unequal reconciled words pass the independent
verification tag is at most $2^{-r}$. On matched accepted blocks,
Theorem~\ref{th:direct} gives the stated error from the squared
reconstruction bound $\Delta$. The comparison is made on
subnormalized states, so no division by the acceptance probability
is required.
\end{proof}

\paragraph{Physical-device replacement.}
Let $\mathcal I$ replace the accepted keys by identical uniform keys
of the announced length while preserving the transcript and Eve's
marginal. If the physical output $\rho$ and modeled output $\sigma$
satisfy $d(\rho,\sigma)\le e$ in trace distance, then
\[
 d(\rho,\mathcal I\rho)
 \le d(\rho,\sigma)+d(\sigma,\mathcal I\sigma)
      +d(\mathcal I\sigma,\mathcal I\rho)
 \le d(\sigma,\mathcal I\sigma)+2e .
\]
Thus $\varepsilon_{\rm ext}=2e$ suffices under this hypothesis.
A bound proved directly for the increase in security distance enters
only once.

\paragraph{Finite-resolution measurements.}
With deterministic cell certification, restricting to the digital acceptance
event incurs no additional security error. With the statistical uniform-grid
transfer of
Proposition~\ref{prop:adc}, the same theorem applies outside the
single exceptional event. Add $\varepsilon_{\rm dig}$ from
Eq.~\eqref{eq:adcerror} once to the displayed distance bound.
Indeed, refining the classical record by this event leaves two
subnormalized outputs of equal mass on the exceptional branch.
Their distance is at most that mass, and discarding the refinement
cannot increase distance.
The exceptional event is bounded before acceptance, and the bound
holds simultaneously for the score and Bob-energy residuals. In
both cases, the reconstruction domination must hold for the actual
digitized transcript.

\subsection{Variable key lengths for disjoint score bands}\label{sec:bands}
Following the variable-length formulation of
Refs.~\cite{tupkary,navarro}, fix thresholds
$\tau_0>\cdots>\tau_{N-1}$ and lengths $\ell_0,\ldots,\ell_{N-1}$
before transmission. Announce the largest index $j$ for which the
score is certified to be at most $\tau_j$, and abort if no index
qualifies. Set $\tau_N=-\infty$. The true score $S$ of a passing
record belongs to a unique band $\tau_{i+1}<S\le\tau_i$ outside the
rounding exceptional event. Then $j\le i$ (Figure~\ref{fig:bands}).
The index $i$ refines the classical record only in the proof.
All thresholds use the same score coefficients and quantizer, so
Proposition~\ref{prop:adc} contributes a single $\eps_{\rm dig}$.

\paragraph{Reconstruction across bands.}
Assume the same cutoff and Bob-energy residuals for all thresholds,
and form each band by restricting the corresponding cumulative
score comparison to that band. This requires a common frame
expansion before the score exclusion. Let $W$ be the remaining
coefficient mass after the common Bob-energy exclusion, so that
$w_B+W\le(qf_*)^{-1}$. At threshold $\tau_i$ the score-excluded
and surviving regions partition this mass. Use the fixed-length
hypotheses on that partition with margins $u_{S,i}$ and smoothing
allowance $\delta_i$. Let $D_i$ be the sum of the score and smoothing
residuals restricted to band $i$. With $G$ formed by stacking the
corresponding restricted comparisons, the common-column identity on
accepted records is
\[
 A-G=E_{\rm cut}+E_B+\sum_i D_i .
\]
For each band we have
\[
 \|D_i\|_2^2\le qW\bigl(e^{-u_{S,i}}+f_* C_q\F\delta_i\bigr).
\]
The bound follows by Cauchy--Schwarz on the two coefficient masses
and contraction under restriction. Distinct bands occupy disjoint
classical columns, although their compatible Gaussian regions
may overlap. Thus $\|\sum_i D_i\|_2^2=\sum_i\|D_i\|_2^2$.
Combining this norm with $\sqrt{q w_B e^{-u_B}}$ by
Cauchy--Schwarz on $W,w_B$, then adding the cutoff error, gives
\begin{equation}\label{eq:band-delta}
 \Delta_N=\left(\sqrt{q_E}+
 \sqrt{\frac{e^{-u_B}+\sum_i e^{-u_{S,i}}}{f_*}
            +C_q\F\sum_i\delta_i}\right)^2
\end{equation}
as an upper bound on the total squared error. The common residual
hypothesis is essential for charging Bob's energy exclusion only once.
For $N=1$ this expression reduces to~\eqref{eq:delta}.

\begin{figure}[htbp]
\centering
\includegraphics[width=.43\linewidth]{figures/bands.pdf}
\caption{Precommitted score thresholds determine the publicly
announced key length. The true continuous score band is used only in
the proof. Conservative digitized certification gives $j\leq i$
outside the ADC exceptional event.}
\label{fig:bands}
\end{figure}

\begin{proposition}[Joint extraction for a finite set of lengths]
\label{prop:bands}
For each announced $j$ choose a fresh exact-collision hash with
$2^{\ell_j}$ outputs, independently of the records given $j$.
Suppose the squared reconstruction errors over all accepted
matched blocks, indexed by $(i,j)$ with $0\leq j\leq i<N$, sum to
at most $\Delta$. For each pair assume the common-column representation
of Theorem~\ref{th:direct}, with one dominating operator per
transcript shared by all raw words. Suppose their traces sum to at most
$\Lambda_{ij}$ over the public transcripts in that pair. If
\begin{equation}\label{eq:band-budget}
 \sum_{i=0}^{N-1}\sum_{j=0}^{i}
       2^{\ell_j}\Lambda_{ij}
 \leq\varepsilon_{\rm PA}^2,
\end{equation}
then the distance from the real output to the ideal output with a
uniform key of the announced length and the same joint marginal
on the transcript and Eve, summed over all branches, is at most
\[
 \Delta+\frac{\varepsilon_{\rm PA}}{2}(1+\sqrt\Delta).
\]
\end{proposition}

\begin{proof}
Include the true band and announced label in the classical block
index of the mixed-term hashing inequality in
Theorem~\ref{th:direct}. The squared trace factor is the sum in
Eq.~\eqref{eq:band-budget}. The second squared factor is bounded by the total mass for
$GA^\dagger$ and by the total squared error for $(A-G)G^\dagger$.
A single seed for each public label suffices because the expectation
is linear in the sum over its hidden bands. The proof of Theorem~\ref{th:direct} therefore
applies jointly to all labels. Discarding the unannounced true band
is a classical channel and cannot increase trace distance.
Verification, authentication, device replacement and the ADC
exceptional event contribute the same additional terms as for
the fixed-length protocol.
\end{proof}

\paragraph{An explicit length rule.}
Take $\delta_i=\delta/N$ and $u_{S,i}=u_S+\ln N$. Then
\eqref{eq:band-delta} equals~\eqref{eq:delta}. Let $b_i$ bound the
Petz leakage for the resulting region at $\tau_i$, and take
$R_i=2^{nb_i}(N/\delta)^{1/\theta}$. Suppose that restriction to
the announced label preserves the initial domination at each
threshold and that $d$ bounds the subsequent disclosure for each
pair. The pair budget covers the announcement of $j$. Additional
messages used to select $j$ remain subject to the disclosure
hypotheses above. The proof of Theorem~\ref{th:key} gives
$\Lambda_{ij}\le 2^{d+r-m}C_q\F R_i/4$.
Reserving $\pa^2/N^2$ for every admissible pair in
\eqref{eq:band-budget} yields the sufficient rule
\[
 \ell_j\le K-r-n\max_{i\ge j} b_i-\bits(C_q\F)
 -\frac{\bits(N/\delta)}{\theta}+2-2\bits(N/\pa).
\]
Labels with no positive admissible length may be assigned abort.
The maximum accounts for every true band consistent with the
announcement. Table~\ref{tab:menus} gives the two explicit costs relative to
one length, holding $\theta$ fixed. The change in $b_i$ due to
the increased score margin is additional.

\begin{table}[htbp]
\centering
\caption{Additional costs in bits under equal smoothing allocation
and a uniform bound of $\pa^2/N^2$ per band pair.}\label{tab:menus}
\begin{tabular}{ccc}
\hline
Lengths $N$&
Additional smoothing cost&
Additional PA cost\\
\hline
$1$&$0$&$0$\\
$32$&$5/\theta$ bits&$10$ bits\\
$128$&$7/\theta$ bits&$14$ bits\\
\hline
\end{tabular}
\end{table}

An expected yield would weight $\ell_j$ by the unconditional
probability of accepting with label $j$. Neither the distribution
of labels nor a throughput improvement follows from this allocation.
\FloatBarrier

\section{Numerical results and discussion}\label{sec:numerics}
This section evaluates the finite-key budget under a common probabilistically
shaped 256-ary quadrature amplitude modulation (PS-256-QAM) source and a common
three-test acceptance rule. The comparison varies the detector model and the
privacy-amplification estimate. Both extraction methods use the same outcome-independent smoothing bound. The numerical calculations are conditional
on block acceptance and do not include authentication-key consumption or the
probability of acceptance.

\subsection{Matched comparison of detector and extraction models}
Figure~\ref{fig:rates} compares ideal detection with a trusted receiver having
efficiency $\etad=0.72$ and electronic noise $\nuel=0.04$ SNU. Within each
detector model, the replacement and direct-extraction calculations use the same
source, test coefficients, thresholds, source-comparison costs, frame
parameters, reconciliation benchmark, and R\'enyi order. The residual-error
allocation is adjusted to the applicable privacy-amplification estimate. Within
each row the comparison therefore isolates the effect of postponing the
trace-distance estimate until after hashing.

\fig{rates}{Matched numerical estimates for PS-256-QAM at $\eps=10^{-80}$ and the reconciliation benchmark specified in Appendix~\ref{app:rates}. Rows show ideal and trusted nonideal detection. Columns show block lengths $n=10^8,10^{10},10^{12}$. Curves compare trace-distance replacement before hashing with direct privacy amplification. The logarithmic vertical axes display positive estimates for accepted blocks.}{fig:rates}

At $40\,\mathrm{km}$ and $n=10^8$, the ideal-detector estimates
are $0.00824014$ and $0.01473430$ bits per symbol for replacement
and direct extraction, respectively. Of the increase of approximately
$6{,}494$ bits per million symbols, the change in the estimated leakage
contributes $5{,}979.6$ and the reduction in the smoothing cost
contributes $514.6$. The larger admissible squared error permits
smaller exclusion margins at the same measured thresholds. This
restricts the compatible region, which accounts for the larger of
the two contributions.

For the trusted nonideal receiver at the same distance and block
length, the signed budgets are $-5{,}451$ and $571{,}093$ bits,
respectively. The former yields no key under the assumed allocation.
The latter corresponds to $0.00571093$ bits per symbol. The sign
of a small numerical budget is sensitive to the accuracy of the
source and leakage estimates.

The plotted rates use continuous acceptance thresholds. The ADC example in
Section~\ref{sec:finite} quantifies the correction needed to certify those
thresholds from digitized outcomes. It does not by itself establish the
performance of a complete digitized reconciliation implementation.

\subsection{Numerical protocol and limitations}
The source is the regular $16\times16$ PS-256-QAM constellation with
discrete-Gaussian probabilities defined in Eq.~\eqref{eq:qam}, using $V=1$ and
grid spacing $D_{\rm grid}=0.64$. The block lengths are $10^8$, $10^{10}$, and
$10^{12}$ symbols. We use channel excess noise $\xi=0.01$ SNU and fibre
attenuation $0.2$ dB/km. The retained length after disclosure is set to
$K=\lfloor0.90n I_8(\rho)\rfloor$, with $I_8$ defined in
Appendix~\ref{app:rates}. The factor $0.90$ is a benchmark retention assumption.
No particular error-correcting code is asserted to attain it.

For each plotted point, the compatible-region leakage is estimated by a local
search over the real parameters of the Gaussian frame. The numerical
source-comparison costs use floating-point matrix calculations. The searches and
tolerances are specified in Appendix~\ref{app:rates}. Since neither the
source-comparison constants nor the compatible-region maxima have
interval-certified bounds, the curves are numerical estimates and do not certify
a distance limit or security claim for a particular implementation. A rigorous
key-length statement follows only when the hypotheses of Theorem~\ref{th:key},
including the reconstruction and transcript bounds, are verified for the
protocol under consideration.

\section{Conclusion}
The trusted receiver changes both the inference from an observed
energy to an incident photon number and the conditional state used
to bound Eve's information. The same private Gaussian noise also
controls rounding errors on a uniform grid. A single probability
bound suffices for all thresholds of a fixed correlation score.
For general bounded cells the deterministic criterion remains
applicable even in the ideal-detector limit.

Direct privacy amplification bounds the quadratic residual by
$\Delta$ and the mixed products by $\pa(1+\sqrt{\Delta})/2$. The argument extends
to publicly selected lengths by summing the weighted domination
bounds over the possible outputs. This extension separates the
cost of announcing a length from the allocation of reconstruction
error across score bands.

Application to a particular digital reconciliation protocol requires
a proof of the common operator bound for its initial public record.
A certified numerical key length further requires uniform source
and leakage bounds. An expected yield would also require the
probabilities of abort and of selecting each length under a specified
channel model. The numerical comparisons in this work concern
accepted blocks.

\paragraph{Formal verification.}
The accompanying Lean~4 supplement proves the direct extraction
bound of Theorem~\ref{th:direct} under its amplitude comparison
hypotheses and the exact collision probability for binary Toeplitz
hashing. Its scope excludes optical reconstruction, protocol
composition and numerical searches.

\section*{AI Disclosure Statement}
\begingroup\interlinepenalty=10000
Hou-Man Chin proposed and directed the project, suggesting the trusted-receiver
extension and the direct-extraction approach.
OpenAI GPT developed the proof, carried out the Lean 4 formalization and drafted
the manuscript with guidance from Hou-Man Chin and follow-up editing by authors and AI models.
The mathematical derivations have not been read or verified by any human.
\par\endgroup

\section*{Acknowledgements}
Co-funded by the European Union under Grant Agreement No. 101305042 (TRUSTQ). Views and opinions expressed are those of the author(s) only and do not necessarily reflect those of the European Union or the granting authority. Neither the European Union nor the granting authority can be held responsible for them.
\appendix

\section{Parameters of the rate calculation}\label{app:rates}
This appendix records the deterministic parameter choices used for the numerical
estimates in Section~\ref{sec:numerics}. The honest channel is used to choose
the test and frame parameters. Security, when the stated analytical hypotheses
hold, is against arbitrary coherent attacks and does not assume an honest
channel.

\paragraph{Constellation and channel.}
For $j,k\in J=\{-15/2,-13/2,\ldots,15/2\}$, let
\begin{equation}\label{eq:qam}
 z_{jk}=D_{\rm grid}(j+ik),\qquad
 \alpha_{jk}=\lambda\bar z_{jk},\qquad
 p_{jk}=\frac{\exp[-|z_{jk}|^2/(1+V)]}{Z_{\rm norm}},
\end{equation}
where $D_{\rm grid}=0.64$, $V=1$, $\lambda^2=V/(1+V)$, and $Z_{\rm norm}$
normalizes the probabilities. The mean photon number is
$P_s=\sum_{jk}p_{jk}|\alpha_{jk}|^2\simeq0.99999435$. We use $\xi=0.01$ SNU and
$T=10^{-0.02d}$ for distance $d$ in kilometres. Ideal detection has
$\etad=\vdet=1$. The trusted receiver has $\etad=0.72$ and $\nuel=0.04$ SNU,
hence $\vdet=1+\nuel=1.04$ and $\tdet=\vdet-\etad=0.32$ under the variance
convention of Section~\ref{sec:protocol}.

\paragraph{Reconciliation benchmark.}
Following the eight-dimensional reconciliation benchmark~\cite{lev2008,lev}, we take
\[
 \rho=\frac{\etad T P_s}{\vdet+\etad T\xi/2},\qquad
 K=\lfloor0.90 n I_8(\rho)\rfloor,
 \qquad I_8(\rho)=2\mathbb E_W C_{\rm bin}(\rho W/8),
\]
where $W$ has a chi-squared distribution with eight degrees of freedom and
$C_{\rm bin}$ is the mutual information of an equiprobable binary input over a
real additive Gaussian channel. The factor $0.90$ specifies the assumed fraction
of retained reference information.

\paragraph{Score and acceptance thresholds.}
For a channel of transmissivity $T$, the physical moments used to
select the thresholds are
\[
 (A,B,z)=\left(P_s/\lambda^2,\ 1+T(P_s+\xi/2),\
                 \sqrt{T} P_s/\lambda\right).
\]
The corresponding measured moments follow from
Section~\ref{sec:optical}. Using the pre-detector covariance $V_{AB}$
and two-mode conditional covariance $V_c$ of Section~\ref{sec:port},
the honest-channel Holevo information is
$\chi(A,B,z)=S(AB)-S(AF|Y)$, where each symplectic eigenvalue $\nu_k$
of $V_{AB}$ or $V_c$ contributes $g((\nu_k-1)/2)$ with
$g(x)=(x+1)\bits(x+1)-x\bits x$. At each distance and block length we
evaluate derivatives of $\chi(A,B,z)$ by
centered finite differences of step $10^{-7}$. In the derivative calculation,
shift $B$ by $32/(\etad\sqrt n)$ to remain inside the physical region. Set
\[
 a=-\frac{\sqrt{\etad}\,\chi_z}{2\chi_B},\qquad
 h=\max\{a^2,\etad\chi_A/\chi_B\}.
\]
Multiply the unshifted honest means of the score, joint energy, and Bob energy
by $1+\sqrt{28/n}+14/n$ to set the three thresholds $t_S,t_E,t_B$. Choose
exponential parameters
\[
 s=\min\left\{\frac{27}{\mu_S\sqrt n},\frac{0.00155}{a}\right\},\qquad
 s_B=\frac{27}{\mu_B\sqrt n},\qquad \gamma=\frac{13.5}{\sqrt n},
\]
where $\mu_S$ and $\mu_B$ are the respective unshifted means. The comparison
disk has radius $D_{\max}=8$.

\paragraph{Source-comparison estimate.}
Enumerate the constellation by a single index $j$. For the discrete-to-Gaussian
source map, form the $256\times256$ matrix with entries $e^{-|z_j|^2/2}\bar
z_j^k/\sqrt{k!}$ for $0\leq k<256$, and compute its orthonormal QR factor $Q$.
Set $W=Q\,\mathrm{diag}((1+d_k)^{-1/2})$ with $d_k\geq0$. Define
\[
 U_{jl}=\sqrt{p_j}e^{-|\alpha_j|^2/2}\alpha_j^l/\sqrt{l!},\quad 0\leq l<150,
 \qquad \rho_k=\|(Q^\dagger U)_k\|^2,
 \qquad Z_0=1+\sum_k\rho_kd_k.
\]
For the score comparison, expand the source-comparison matrices of
Ref.~\cite[Eq.~(3.4)]{lev} in $Y/8$ and $\bar Y/8$, conjugate the first by
$\mathrm{diag}(\sqrt{1+d_k})$, and subtract the second. Use total polynomial
degrees $9,6,4$ for $n=10^8,10^{10},10^{12}$, respectively. At degree $p$, the
truncation-tail allowance on diagonal $k$ is
\[
 (1+d_k)2e^{r_{\rm tail}}\frac{r_{\rm tail}^{p+1}}{(p+1)!},\qquad r_{\rm tail}=32(8sa).
\]
Starting with $d_k=0$, increase the entries to cover row deficits for weighted
diagonal dominance, with weights $\sqrt{\max(\rho_k,10^{-29})}$. Include the
joint energy test at its exponential parameter in the same iteration. The
Bob-energy test uses the unweighted source-comparison norm. Set
$\kappa=\ln(Z_0+2\cdot10^{-14})$ per mode and $\ln\mathcal F_A=n\kappa$. These
source-comparison values are floating-point estimates and are not
interval-certified.

\paragraph{Frame cutoff and R\'enyi order.}
Set $q=0.006n$. Replace the exponent $K_E+1$ in~\eqref{eq:cutoff}
by a real variable $k$ and equate the right-hand side to
$(\eps/100)^2$. We use the conservative choice $K_E=\lceil k\rceil$. Choose the frame truncation parameter by
bisection such that the frame-miss estimate of Ref.~\cite[Sec.~3]{lev}, at
degree $K_E+q-1$, is at most $e^{-400}$. Let $f_*$ be one minus this miss
estimate and use $C_q=T_\mu/(qf_*)$, where $T_\mu$ is the truncated frame
normalization of Ref.~\cite[Eq.~(3.15)]{lev}.

Let $b_0(\theta)=\log_2(H_\theta)/\theta$, where $H_\theta$ is
the upper bound on the ideal-detector Petz moment in
Ref.~\cite[Eq.~(3.11) and Appendix~B]{lev}. For both detector
models, estimate the initial slope at the shifted reference by
\[
 D_b=\frac{b_0(2\cdot10^{-4})-b_0(10^{-4})}{10^{-4}},\qquad
 \theta=\sqrt{\frac{\ln(C_q\mathcal F_A)-\ln((\eps/8)^2/4)}{nD_b\ln2}}.
\]
Use the same $\theta$ for the replacement and direct-extraction calculations at
fixed detector, distance and block length. For ideal detection, optimize
the upper bound $b_0$ over the compatible region. For trusted detection,
use the exact two-mode conditional Petz overlap formula in
Eqs.~\eqref{eq:trustedmoment} and~\eqref{eq:trusteddet} on the physical
pre-detector state. Thus the leakage objective is matched within each
detector model but differs between models.

\paragraph{Residual, tag, and extraction allocations.}
Set $\eps=10^{-80}$, $r=\lceil\log_2(8/\eps)\rceil$, and $\varepsilon_{\rm
PA}=\eps/4$. Use $M_0=(\eps/8)^2$ for replacement and $M_0=\eps/4$ for direct
extraction. In both cases allocate
\[
 e^{-u_S}=e^{-u_B}=\frac{f_*M_0}{3},\qquad
 \delta=\frac{M_0}{3C_q\mathcal F_A}.
\]
Together with the cutoff target, this gives the design bound
\[
 \Delta\leq\left(\frac{\eps}{100}+\sqrt{M_0}\right)^2.
\]
Both calculations use the inherited outcome-independent smoothing debit
$\log_2(1/\delta)/\theta-2$ bits. The replacement calculation charges
$2\sqrt\Delta+\Delta$ for state replacement before hashing and the hashing term
$\varepsilon_{\rm PA}(1+\sqrt\Delta)/2$. The direct calculation charges
$\Delta+\varepsilon_{\rm PA}(1+\sqrt\Delta)/2$. The verification failure term is
$2^{-r}$. Authentication and device-replacement errors are set to zero for these
conditional numerical illustrations. The integer key length is rounded down.

\paragraph{Search grid and precision.}
Evaluate distances every $5$ km up to $50$, $95$, and $140$ km for block lengths
$10^8$, $10^{10}$, and $10^{12}$, respectively, with a $2$ km grid over the last
$20$ km of each range. Optimize the compatible leakage over the five real
parameters of the $2\times2$ complex matrix-ball element in
Ref.~\cite[Appendix~A]{lev}. These comprise two singular values, two unitary
mixing weights, and one relative phase after fixing the global phase so $z$ is
real and nonnegative. Perform two searches with random seeds 0 and 31, each
initialized at the honest reference and six randomized points. Use
sequential least squares programming (SLSQP) for both models. For the
trusted receiver, first optimize a smooth approximation, then use
COBYLA to refine up to three top candidates per search with the exact
overlap formula. Retain the largest leakage found within the constraint
tolerance across both searches. For the trusted receiver, recompute
the overlap at that selected point using 50-digit arithmetic.

The per-symbol test tolerance is approximately $10^{-13}$. In 301 of
336 cases the recorded minimum slack is slightly negative within this
tolerance, so strict feasibility is not guaranteed. Since the direct
region lies within the replacement
region, we also evaluate the best direct candidate in the replacement
comparison. The largest absolute difference between the two search
estimates over all 336 cases was $1.37\cdot10^{-6}$ bits per symbol
when rounded upwards. Agreement between local searches does not
bound the difference from the global supremum. Therefore
all plotted rates are numerical estimates and must not be interpreted as
certified distance limits.

\section{Proof of the joint rounding bound}\label{app:adc}
The main challenge in Proposition~\ref{prop:adc} is that ADC rounding
errors depend on the same measurement outcomes that enter the optical
scores. We exploit the receiver's private Gaussian noise to average
over cell positions while preserving that dependence.

\begin{proof}[Proof of Proposition~\ref{prop:adc}]
Condition on Alice's transmitted symbols and the ideal heterodyne
record $y$ in the additive-noise model of Section~\ref{sec:protocol},
which we use solely to compute classical event probabilities. The
$2n$ real quadrature coordinates of the noisy outcome $Y$ are then
independent Gaussians of arbitrary means and common variance
$\sigma^2=(\vdet-\etad)/2>0$. Extend the uniform scalar grid
$Q_w(y)=\phi+w(\lfloor (y-\phi)/w\rfloor+1/2)$ to the
entire real line. On non-saturated records, the extended grid agrees
identically with the physical ADC. For either residual ($b=0$ or
$b=aX$), write $\tilde Y_j$ and $\tilde b_j$ ($j=1,\ldots,2n$) for
the $2n$ real quadrature coordinates of $Y$ and $b$, and set
$u_j=\tilde Y_j-\tilde b_j$ and $e_j=Q_w(\tilde Y_j)-\tilde Y_j$.
Expanding the bias-corrected difference per complex mode gives
\[
 n(\widehat R_b-R_b(Y))=
 \sum_{j=1}^{2n}2u_je_j+\sum_{j=1}^{2n}(e_j^2-\sigma_w^2),
\]
where the second sum is shared by both residuals.

\emph{Step 1. Bound on the linear cross sum.}
Summing the translates of a Gaussian density of variance $s^2$ by
integer multiples of $w$ yields a $w$-periodic density whose Fourier
coefficients have magnitudes $w^{-1}e^{-2\pi^2 s^2 k^2/w^2}$ at
integer frequency $k$. Whenever $s^2\ge\sigma_*^2$, this periodic
density is uniformly bounded above by $F/w$, where
$F=1+2q_*/(1-q_*)$, independently of the Gaussian mean.

For $\lambda=\pm\lambda_0$, fix a rounding error $e\in[-w/2,w/2]$ and
multiply the Gaussian density of $u_j$ by
$\exp(2\lambda u_j e-2\sigma_w^2\lambda^2 u_j^2)$. Completing the
square produces a constant (the integral of the weighted density over
$\mathbb R$) times a Gaussian density of variance $\sigma_*^2$. At
fixed $e$, the admissible values of $u_j$ lie on a translated lattice
of spacing $w$. Applying the uniform periodic-density bound and
integrating over $e$ yields
\[
 \E e^{2\lambda u_j e_j-2\sigma_w^2\lambda^2 u_j^2}
 \le F\,\E e^{2\lambda u_j W-2\sigma_w^2\lambda^2 u_j^2}\le F ,
\]
where $W$ is independent of $u_j$ and uniform on $[-w/2,w/2]$. The
final inequality uses $\E e^{xW}\le e^{\sigma_w^2 x^2/2}$, which
follows by termwise comparison of the Taylor series of
$\sinh(xw/2)/(xw/2)$ with the exponential series. Multiplying over
all $2n$ coordinates and applying Markov's inequality on the event
$\sum_{j=1}^{2n} u_j^2\le nB_0$ bounds each tail beyond
$\sqrt{8\sigma_w^2 B_0 nU}$ by $F^{2n}e^{-U}$.

\emph{Step 2. Bound on the shared sum of squares.}
Applying the same periodic-density bound to the original unshifted
Gaussians (of variance $\sigma^2\ge\sigma_*^2$) shows that, for
either sign, the exponential moment of
$\sum_{j=1}^{2n}(e_j^2-\sigma_w^2)$ is at most $F^{2n}$ times that of
$2n$ independent uniform rounding errors. Because each squared uniform
error has mean $\sigma_w^2$ and lies in $[0,w^2/4]$, Hoeffding's
exponential inequality bounds each tail beyond $(w^2/4)\sqrt{nU}$ by
$F^{2n}e^{-U}$.

\emph{Step 3. Union bound across exceptional events.}
There are four linear tails (two signs for each of $b=0$ and $b=aX$)
and two shared square-sum tails. Summing the six tail bounds and
dividing the combined deviation threshold by $n$ gives~\eqref{eq:margin}
and~\eqref{eq:adcerror}. Since the bound is uniform over the
conditioned symbols and ideal heterodyne record, averaging completes
the proof without conditioning on acceptance.
\end{proof}


\small
\begin{thebibliography}{99}
\bibitem{lev} A. Leverrier, \emph{Finite-key security of discrete-modulation CVQKD}, \href{https://hexagonmath.org/2612.04286v1}{Hexagon 2612.04286v1} (2026).
\bibitem{kamin} L. Kamin, I. George, J. Burniston and F. Kanitschar, \emph{Unconditional Security of Discrete-Modulated CV-QKD from Infinite-Dimensional MEAT}, \href{https://arxiv.org/abs/2609.16105v1}{arXiv:2609.16105v1} (2026).
\bibitem{ghorai} S. Ghorai, P. Grangier, E. Diamanti and A. Leverrier, \emph{Asymptotic security of continuous-variable quantum key distribution with a discrete modulation}, \href{https://doi.org/10.1103/PhysRevX.9.021059}{Phys. Rev. X \textbf{9}, 021059} (2019).
\bibitem{lin} J. Lin and N. L\"utkenhaus, \emph{Trusted Detector Noise Analysis for Discrete Modulation Schemes of Continuous-Variable Quantum Key Distribution}, \href{https://doi.org/10.1103/PhysRevApplied.14.064030}{Phys. Rev. Applied \textbf{14}, 064030} (2020).
\bibitem{kanitschar} F. Kanitschar, I. George, J. Lin, T. Upadhyaya and N. L\"utkenhaus, \emph{Finite-size security for discrete-modulated continuous-variable quantum key distribution protocols}, \href{https://doi.org/10.1103/PRXQuantum.4.040306}{PRX Quantum \textbf{4}, 040306} (2023).
\bibitem{yamano} S. Yamano et al., \emph{General treatment of Gaussian trusted noise in continuous variable quantum key distribution}, \href{https://arxiv.org/abs/2305.17684}{arXiv:2305.17684} (2023).
\bibitem{navarro} M. Navarro, M. Ara\'ujo, A. Ac\'in and C. Pascual-Garc\'ia, \emph{Effective discrete-modulated continuous variable QKD under general attacks using dimension reduction}, \href{https://arxiv.org/abs/2606.20346v3}{arXiv:2606.20346v3} (2026).
\bibitem{lupo} C. Lupo and Y. Ouyang, \emph{Quantum key distribution with nonideal heterodyne detection: Composable security of discrete-modulation continuous-variable protocols}, \href{https://doi.org/10.1103/PRXQuantum.3.010341}{PRX Quantum \textbf{3}, 010341} (2022).
\bibitem{bauml} S. B\"auml, C. Pascual-Garc\'ia, V. Wright, O. Fawzi and A. Ac\'in, \emph{Security of discrete-modulated continuous-variable quantum key distribution}, \href{https://doi.org/10.22331/q-2024-07-18-1418}{Quantum \textbf{8}, 1418} (2024).
\bibitem{lin2019} J. Lin, T. Upadhyaya and N. L\"utkenhaus, \emph{Asymptotic Security Analysis of Discrete-Modulated Continuous-Variable Quantum Key Distribution}, \href{https://doi.org/10.1103/PhysRevX.9.041064}{Phys. Rev. X \textbf{9}, 041064} (2019).
\bibitem{lev2017} A. Leverrier, \emph{Security of Continuous-Variable Quantum Key Distribution via a Gaussian de Finetti Reduction}, \href{https://doi.org/10.1103/PhysRevLett.118.200501}{Phys. Rev. Lett. \textbf{118}, 200501} (2017).
\bibitem{pascual} C. Pascual-Garc\'ia, S. B\"auml, M. Ara\'ujo, R. Liss and A. Ac\'in, \emph{Improved finite-size key rates for discrete-modulated continuous-variable quantum key distribution under coherent attacks}, \href{https://doi.org/10.1103/PhysRevA.111.022610}{Phys. Rev. A \textbf{111}, 022610} (2025).
\bibitem{tupkary} D. Tupkary, E. Y.-Z. Tan and N. L\"utkenhaus, \emph{Security proof for variable-length quantum key distribution}, \href{https://doi.org/10.1103/PhysRevResearch.6.023002}{Phys. Rev. Research \textbf{6}, 023002} (2024).
\bibitem{lev2008} A. Leverrier, R. All\'eaume, J. Boutros, G. Z\'emor and P. Grangier, \emph{Multidimensional reconciliation for a continuous-variable quantum key distribution}, \href{https://doi.org/10.1103/PhysRevA.77.042325}{Phys. Rev. A \textbf{77}, 042325} (2008).
\bibitem{portmann} C. Portmann and R. Renner, \emph{Security in quantum cryptography}, \href{https://doi.org/10.1103/RevModPhys.94.025008}{Rev. Mod. Phys. \textbf{94}, 025008} (2022).
\bibitem{laudenbach} F. Laudenbach, C. Pacher, C.-H. F. Fung, A. Poppe, M. Peev, B. Schrenk, M. Hentschel, P. Walther and H. H\"ubel, \emph{Continuous-Variable Quantum Key Distribution with Gaussian Modulation---The Theory of Practical Implementations}, \href{https://doi.org/10.1002/qute.201800011}{Adv. Quantum Technol. \textbf{1}, 1800011} (2018).
\bibitem{lodewyck} J. Lodewyck et al., \emph{Quantum key distribution over 25 km with an all-fiber continuous-variable system}, \href{https://doi.org/10.1103/PhysRevA.76.042305}{Phys. Rev. A \textbf{76}, 042305} (2007).
\bibitem{tomamichel} M. Tomamichel, C. Schaffner, A. Smith and R. Renner, \emph{Leftover Hashing Against Quantum Side Information}, \href{https://doi.org/10.1109/TIT.2011.2158473}{IEEE Trans. Inf. Theory \textbf{57}, 5524--5535} (2011).
\end{thebibliography}
\end{document}